\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[a4paper,textwidth=158mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{9,77,88}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},
pdftitle={Quantitative Sato--Tate for joint Frobenius spectra of abelian varieties},
pdfsubject={Prime sums, semialgebraic sets and short intervals over number fields}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathcal P}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}

\newcommand{\Lx}{L_x}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\USp}{USp}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Res}{Res}

\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\Cl}{Cl}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\parbox{.84\textwidth}{\centering\Large\bfseries \@title\par}\end{center}}
\renewcommand{\@setauthors}{\vskip7pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip8pt}
\makeatother
\title[Quantitative Sato--Tate for joint Frobenius spectra]{Quantitative Sato--Tate for joint Frobenius spectra of abelian varieties}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{27 December 2026}
\begin{document}
\begin{abstract}
Let $A_1,\ldots,A_b$ be abelian varieties over a number field.
For any fixed polynomial in their normalized Frobenius coefficients,
the sum over prime ideals of norm at most $x$, centered at its
Sato--Tate mean, is $O(\sqrt{x}\log(2x))$. One may prescribe a
conjugacy class in a fixed finite Galois extension. We also give a
uniform estimate for semialgebraic sets of bounded complexity.
If the joint compact group has dimension $d$, the discrepancy
in probability is $O((x^{-1/2}\log^2(2x))^{1/(d+7/2)})$.
The estimates give joint equidistribution in intervals of length
$Y\le x$ when $Y/(\sqrt{x}\log^2 x)$ tends to infinity.
We use the measured frames of an earlier paper and the joint
Frobenius law of OpenAI. The uniform estimate comes from a bound
for pairs of plane waves on the measured group.
\end{abstract}
\maketitle
\section{Prime sums and sets of spectra}\label{sec:results}

For two abelian varieties $A,B$ over $\Q$, the product
$a_p(A)a_p(B)/p$ of their normalized traces tests a correlation at
the \emph{same} prime. For instance, if
$\Hom_{\overline{\Q}}(A,B)=0$, we obtain
\begin{equation}\label{eq:pair}
  \sum_{\substack{p\le x\\p\ {\rm good}}}
          \frac{a_p(A)a_p(B)}{p}\ll_{A,B}\sqrt{x}\log(2x).
\end{equation}
Here $a_p$ is the trace on the first cohomology. There is no
restriction on either dimension. For a different question, one may
ask how often these two normalized traces lie in specified intervals.
An estimate for each fixed moment leaves open the dependence on the
number of moments used to approximate an interval. We treat the two
questions by working with pairs of functions on a compact group.

\subsection{The joint law}
Fix a number field $k$, abelian varieties $A_1,\ldots,A_b$ of
positive dimensions $g_i$ over $k$, and a finite Galois extension
$F/k$ with group $\Delta$. The trivial extension is allowed. Let
$S$ contain the bad places, the places over the auxiliary prime
$\ell$, and those ramified in $F$. We only count finite places
outside this fixed finite set. Write $q_v=Nv$ and $a_v\in\Cl(\Delta)$
for the class of arithmetic Frobenius. Denote by $u_{v,i}$ the
unordered spectrum of arithmetic Frobenius on the rational Tate
module of $A_i$, divided by $\sqrt{q_v}$. Equivalently use geometric
Frobenius on $H^1$. For a tuple of spectra $u$ let $P(u)$ collect the
nonconstant coefficients of
$\prod_{\alpha\in u_i}(1-\alpha T)$ for each $i$. They are real.
Our observations include their powers
\[
        z_v^{(j)}=(P(u_v^j),a_v^j),\qquad z_v=z_v^{(1)}.
\]
The powers are taken on the eigenvalues and the finite group before
forming the coefficients and the conjugacy class.

Take the joint Zariski closure of the Galois image on the Tate
modules, the cyclotomic character and $\Delta$. After a fixed
identification $\overline{\Q}_\ell\simeq\C$, let $J$ be a maximal
compact subgroup of the kernel of the cyclotomic coordinate.
We use its image on all the indicated modules and the label.
Up to conjugation $J\subset\prod_i\USp(2g_i)\times\Delta$.
Put $d=\dim_\R J$, and let $\mu$ denote the image of probability
Haar measure under
\[
    Z((u_i)_i,a)=(P(u),[a]).
\]
We also write $\mu(f)=\int f\,\dd\mu$. The joint Frobenius law
\cite[Definition 9.6 and Theorem 9.7]{VII} identifies $\mu$ with
the limiting distribution of $z_v$. The label has mass
$|C|/|\Delta|$ at $C\in\Cl(\Delta)$. Write $\mu_C$ for the
conditional probability on the coefficients there. All implied
constants below may depend on the fixed arithmetic data.

\begin{theorem}\label{th:fixed}
Let $f$ be a polynomial in the coefficients for each label, with
complex coefficients. For $x\ge 2$ put $\Lx=\log(2x)$. Then
\begin{align}
 \sum_{\substack{q_v^j\le x\\j\ge1}}(\log q_v)\big(f(z_v^{(j)})-\mu(f)\big)
          &\ll_f \sqrt{x}\Lx^2,\label{eq:powers}\\
 \sum_{q_v\le x}\big(f(z_v)-\mu(f)\big)
          &\ll_f \sqrt{x}\Lx .\label{eq:primes}
\end{align}
In particular, for a fixed polynomial $\Phi$ and any $C\in\Cl(\Delta)$,
\begin{equation}\label{eq:conditional}
 \sum_{\substack{q_v\le x\\ a_v=C}}
       \big(\Phi(P(u_v))-\mu_C(\Phi)\big)
       \ll_\Phi\sqrt{x}\Lx .
\end{equation}
\end{theorem}

The test for \eqref{eq:conditional} is
$\one_C(\Phi-\mu_C(\Phi))$. Taking the product of the two first
traces gives \eqref{eq:pair} by the description of its mean in
\cite[Theorem 10.2]{VII}. Section~\ref{sec:descent} gives a short
proof of Theorem~\ref{th:fixed}. In particular it does not require
the uniform Fourier estimates used below.

\subsection{Uniformity in the test}
Take $x\ge 3$ and let $I$ be either $(1,x]$, with $Y=x$, or
$(x,x+Y]$ with $0<Y\le x$. Set
\[
    L(I)=\int_{I\cap[2,\infty)}\frac{\dd t}{\log t},\qquad
    R=\frac{\sqrt{x}\Lx^2}{Y},\qquad
    N_I(B)=\#\{v:q_v\in I,\ z_v\in B\}.
\]
For the estimates involving $R$ suppose $R\le 1$. We use a fixed
compact coefficient box containing all the spectra in coefficient
coordinates. On its product with the labels take Euclidean distance
plus the discrete metric. A set has complexity at most $M$ if, for
each label, it is a Boolean combination of sign conditions on at most
$M$ real polynomials of degree at most $M$. Their coefficients may
vary freely.

\begin{theorem}\label{th:sets}
With the data above, the following estimates hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item For each fixed $f$ smooth on a neighborhood of the box at
each label,
\[
       \sum_{q_v\in I} f(z_v)= L(I)\mu(f)+O_f(\sqrt{x}\Lx).
\]
This estimate also holds when $R>1$.
\item For $0<\gamma\le 1$ and $\|f\|_\infty+[f]_\gamma\le 1$, where
$[f]_\gamma$ is the H\"older seminorm of order $\gamma$,
\begin{equation}\label{eq:holder}
 \left|\frac1{L(I)}\sum_{q_v\in I}f(z_v)-\mu(f)\right|
                  \ll_\gamma R^{\gamma/(d+3)} .
\end{equation}
\item Uniformly over sets $B$ of complexity at most $M$,
\begin{equation}\label{eq:sets}
       \left|\frac{N_I(B)}{L(I)}-\mu(B)\right|
                \ll_M R^{1/(d+7/2)} .
\end{equation}
\end{enumerate}
\end{theorem}

In particular one can count joint boxes in the coefficients, with
any choice of endpoints and any prescribed label. The endpoints can
change with $x$ and $Y$. Exact equalities are allowed. The bound is
absolute in probability, so a relative asymptotic for a shrinking
target requires its mass to dominate the error. We have
$d\le\sum_i g_i(2g_i+1)$, independently of $[k:\Q]$.
The dimension in the estimates is that of the joint group, even
when some of the factors repeat.

\begin{corollary}\label{cor:short}
If $Y/(\sqrt x\Lx^2)\to\infty$, the joint spectra of the primes in
$(x,x+Y]$ of class $C$ tend in distribution to $\mu_C$. For sets of
complexity at most $M$ in the coefficient box the discrepancy of
these conditional probabilities is $O_M(R^{1/(d+7/2)})$.
\end{corollary}

\begin{proof}
Part (i) with the class indicator gives the denominator
$(|C|/|\Delta|)L(I)+O(\sqrt{x}\Lx)$. Apply part (iii) to the
intersection with the class. For continuous tests use uniform
polynomial approximation and Theorem~\ref{th:fixed}.
\end{proof}

\subsection{Prior estimates and proof}
The arithmetic argument uses the construction of a
measured frame in \cite[\S\S 3--16]{Chen}, based on the arithmetic
intersection theory of \cite{OAI}. The statement of
\cite[Corollary 21.1]{Chen} concerns divisors and curves in arbitrary
dimension. Its proof, on p.~158, first obtains estimates in every
degree with a mean defined by a compact group of measurements.
The polynomial comparison in this paper identifies that mean by
\cite[Theorem 9.7]{VII}. For cohomological traces there is also a
direct identification by the order of the pole
\cite[Theorem 9.2 and Corollary 9.5]{VII}. These are the two
inputs to the fixed polynomial assertion.

For direct truncation, \cite[Theorem 9.7, (9.2)]{VII} gives an
error $O_\varepsilon(x^{1-c_f+\varepsilon})$ in the sum with
weight $\log q_v$, with $c_f>0$ depending on the test. Its
formula (9.3) gives a saving of $1/2-\varepsilon$ in the exponent
for fixed smooth windows in the prime norm. Theorem~\ref{th:fixed}
keeps the sharp cutoff for arbitrary fixed mixed degrees.
In particular we do not require a functional equation for
each such tensor. Theorems 9.7 and 9.8 of \cite{VII} also treat
intervals of length $x^{1-o(1)}$. Theorem~\ref{th:sets}
makes the length dependence explicit for the spectra.

Bucur, Fit\'e and Kedlaya \cite[Proposition 2.5]{BFK} give
Murty's estimate for characters under analytic hypotheses on
their completed $L$-functions. Amri \cite[Theorems 4.1--4.4]{Amri}
treats Galois conditions and sets with controlled boundary under
analytic and independence hypotheses. For estimates in moving
families see El Kaouni \cite{ElK}. In special cases stronger
estimates in the degrees or in auxiliary data are available.
Examples include the results on real multiplication and mixed
products in \cite{GoelRM,GoelMixed} and the estimates for angle
intervals in \cite[Theorem 13.1]{Joint}.

Our test space records the spectra of the specified factors and
the finite class. Distinct conjugacy classes of $J$ can have the
same image. The proof uses the local comparison for projectors
onto those factors, with no comparison asserted for arbitrary
projectors on higher tensors. The extension from fixed polynomials
to sets uses a uniform estimate for plane waves on two copies
of the measured group. In \S\ref{sec:waves} a triangular periodic
function gives this estimate with cubic cost in the frequency.
In \S\ref{sec:sets} we localize each Fourier expansion to a shrinking
neighborhood of the two copies. For an indicator the change between
two consecutive scales is supported near the relative boundary.
This saves half a power of the scale in the Fourier bound.
\section{Identifying the mean in arbitrary dimension}\label{sec:descent}

\subsection{The arithmetic input}
Put $A=\prod_i A_i$ and $B=\Res_{k/\Q}A$, with the product
polarization. Choose a finite Galois extension $L/\Q$ containing
$F$ and fields of definition of the geometric endomorphisms of $B$.
Enlarge it to include the finite data in the construction of
\cite[\S\S 14--15, 21]{Chen}. Write
\[
 \Sigma=\Gal(L/\Q),\qquad \Sigma_0=\Gal(L/k),\qquad
 D=\End^0_{\overline{\Q}}B .
\]
We omit a finite set of rational primes, including those below $S$,
bad reduction for $B$, and ramification in $L$. Denote the retained
primes by $\PP$. We can restore any omitted good places at the end.
Their total contribution to a bounded test is $O(1)$ on primes and
$O(\log(2x))$ on weighted prime powers.

Here is the precise input we use from the earlier construction.
The full set of $\dim B$ columns in
\cite[Propositions 14.1, 15.2]{Chen} gives random elements
$k_p=(U_p,\sigma_p)$ of $\USp(2\dim B)\times\Sigma$, for $p\in\PP$.
The label $\sigma_p$ is arithmetic Frobenius at a selected place
$w$ above $p$. All powers at $p$ use the same choice.
Let $K$ be the closed group generated by the supports of these laws.
Haar measures on compact groups in this paper have total mass one.
We use three properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The label map $K\to\Sigma$ is onto. Indeed the supported
labels above an unramified prime include all conjugates
\cite[\S 19, first paragraph]{Chen}, so Chebotarev applies.
On the common symplectic space $V$ of the comparison, an element
of label $\sigma$ acts on $D_\C$ by $\sigma$.
\item At almost every evaluation at $p$, $U_p$ is conjugate to the
true arithmetic Frobenius on $V$, normalized by $\sqrt p$, by an
element centralizing $D_\C$. The comparison holds for all powers
at once \cite[Proposition 15.2]{Chen}.
\item For every fixed finite dimensional continuous unitary
representation $W$ of $K$,
\begin{equation}\label{eq:matrix}
 \left\|\sum_{\substack{p\in\PP,\ j\ge1\\p^j\le x}}
     (\log p)\big(\E_p W(k_p^j)-\Pi_W\big)\right\|
                 \ll_W\sqrt{x}\Lx^2 ,
\end{equation}
where $\Pi_W$ is the projection onto $W^K$. This is
\cite[Theorem 16.2(ii), (16.4)]{Chen}. The spectral condition
there holds because the normalized eigenvalues are algebraic
at every good prime, with only finitely many choices at a fixed
prime. One may take any three distinct retained primes.
\end{enumerate}
These are results about $B$ with its complete frame. The geometric
argument uses the simultaneous matching of \cite[\S 12]{Chen}
and the calibration of its columns in \cite[\S 13]{Chen}. The
proof of \cite[Corollary 21.1]{Chen} applies this construction to
an arbitrary $B$ of the indicated form. We use the measured group
$K$ throughout the descent, leaving its derived group unspecified.

\subsection{Return to the ground field}
Let $K_0$ be the inverse image of $\Sigma_0$ in $K$. In $D$ take
the projectors $e_i$ onto the factors $A_i$ in the copy indexed by
the given embedding $k\hookrightarrow L$. These are fixed by
$\Sigma_0$. On $K_0$ use the homomorphism
\[
  \rho:K_0\longrightarrow \prod_i {\rm U}(e_iV)\times\Delta,\qquad
  k_0\longmapsto \big((k_0|_{e_iV})_i,\ \sigma(k_0)|_F\big).
\]
Write $H=\rho(K_0)$, and use $Z$ also for its map to coefficient
vectors and the class of the label. Each restriction preserves
the alternating form from the product polarization. In particular
the spectra occur in reciprocal pairs. In fixed bases the matrix
entries of $\rho$ are restrictions of linear forms in the real
matrix coordinates and the finite label indicators on $K$.
We use the same observation after left and right multiplication
by fixed elements of $K$.

For a bounded Borel function $\varphi$ on $H$, choose representatives
$r$ of $K/K_0$ and put
\begin{equation}\label{eq:induce}
  \mathcal I\varphi(u)=
    \sum_{\substack{rK_0\in K/K_0\\urK_0=rK_0}}
                \varphi\big(\rho(r^{-1}ur)\big).
\end{equation}
For class functions the result is independent of the representatives.
Integration gives $\int_K\mathcal I\varphi=\int_H\varphi$, since
each summand is supported on a conjugate of $K_0$ of index
$[K:K_0]$. For a character this is the character of the induced
representation.

\begin{lemma}\label{lem:return}
For $p\in\PP$, $a\ge1$, and $\varphi=f\circ Z$, almost surely
\begin{equation}\label{eq:return}
 (\log p)\mathcal I\varphi(k_p^a)
    =\sum_{\substack{v\mid p\\f_v\mid a}}
         (\log q_v) f(z_v^{(a/f_v)}),
       \qquad f_v=[\kappa(v):\mathbb F_p].
\end{equation}
\end{lemma}
\begin{proof}
The cosets identify with $\Sigma/\Sigma_0$. The orbit of a coset
$rK_0$ under $\sigma_p$ corresponds to
$v=(\sigma(r)^{-1}w)|_k$ and has size $f_v$. These orbits account
for each place over $p$ once. A coset on this orbit is fixed by
$k_p^a$ precisely for $f_v\mid a$.

To check the matrices, let $T_w$ be the true normalized Frobenius
at $w$ and write $U_p=cT_wc^{-1}$ as in (b). Lift $\sigma(r)$ to
a Galois element, with normalized matrix $g_r$ on $V$. Then
$r^{-1}c g_r$ centralizes $D_\C$, since $r$ and $g_r$ have the
same action on that algebra. In this formula $r$ denotes its
matrix coordinate. Thus
\[
  r^{-1} U_p^{f_v} r
   =(r^{-1}c g_r)(g_r^{-1}T_w^{f_v}g_r)(r^{-1}c g_r)^{-1}
\]
is a conjugacy respecting every $e_i$. On the indicated summands
the middle matrix is the normalized return at $v$, with
$p^{-f_v/2}=q_v^{-1/2}$. Its finite label restricted to $F$ has
class $a_v$. Taking the power $a/f_v$ gives the specified value
at each of the $f_v$ cosets. Finally $f_v\log p=\log q_v$.
This is the return calculation of \cite[\S 20, (20.4)]{Chen}
with the factors kept separately.
\end{proof}

\subsection{Polynomial tests}
If $f$ is as in Theorem~\ref{th:fixed}, $\varphi=f\circ Z$ is a
complex linear combination of characters on $H$. In fact each
coefficient is a signed exterior power trace, products are tensor
products, and class functions on the finite quotient are spanned
by characters. The same holds for $\mathcal I\varphi$ on $K$.
Taking traces in \eqref{eq:matrix} and applying
Lemma~\ref{lem:return} yields
\[
  \sum_{q_v^j\le x}(\log q_v)f(z_v^{(j)})
     =\psi_{\PP}(x)\int_H f\circ Z + O_f(\sqrt{x}\Lx^2),
 \qquad
  \psi_{\PP}(x)=\sum_{\substack{p\in\PP,\ j\ge1\\p^j\le x}}\log p .
\]
Subtract the same formula for the constant $\int_H f\circ Z$.
The terms $j\ge2$ contribute $O_f(\sqrt{x}\Lx)$ by the bound on
the number of places above a rational prime. Partial summation
gives \eqref{eq:primes} with mean $\int_H f\circ Z$.

By the prime ideal theorem this mean is the limit of the prime
averages. Theorem 9.7 of \cite{VII}, applied to the Tate modules
with the label $\Delta$, identifies the limit with $\mu(f)$.
This proves Theorem~\ref{th:fixed}. By polynomial approximation
on the compact coefficient box at each label we have also proved
the equality of Borel probability measures
\begin{equation}\label{eq:push}
                    Z_*(\dd h_H)=\mu=Z_*(\dd h_J),
\end{equation}
where $\dd h_G$ denotes Haar probability on $G$.

\begin{lemma}\label{lem:dimension}
The measured image $H$ has real dimension $d$.
\end{lemma}
\begin{proof}
On either group the function
$2\sum_i(2g_i-\Re\Tr u_i)$ is the squared Hilbert--Schmidt
distance of the matrix tuple to the identity. Restrict to the
identity label. The mass where this function is at most $r^2$
is comparable to $r^{\dim G}$ as $r\downarrow0$ by a smooth
coordinate chart at the identity of $G=H$ or $J$. The tuple
together with the label is faithful on each image. The two masses
agree by \eqref{eq:push}, proving the assertion.
\end{proof}

This dimension argument uses only spectra. It avoids identifying
the two groups up to conjugacy and avoids a dimension loss from
restriction of scalars.
\section{A uniform estimate for two plane waves}\label{sec:waves}

Equip $K$ with the vector $j_K(s)$ of real matrix coordinates
and indicators of the individual labels in $\Sigma$. Write
$e_\xi(s)=\exp(\ii\,\xi\cdot j_K(s))$. We require control as
$\xi$ varies. The implicit constant in \eqref{eq:matrix} for a
fixed representation by itself supplies no such control.

For a bounded function $Q$ on $K\times K$ write
\[
 D_u Q=\int_K Q(s,su)\,\dd s-\int_{K\times K}Q(s,t)\,\dd s\,\dd t .
\]
In integrals over compact groups we suppress the subscript on Haar
probability. For vectors $\xi,\eta$ of the appropriate real dimension
let $Q_{\xi,\eta}(s,t)=\overline{e_\xi(s)}e_\eta(t)$.

\begin{proposition}\label{prop:waves}
Uniformly for $\Lambda=1+|\xi|+|\eta|$ and $x\ge2$,
\begin{align}
 \left|\sum_{\substack{p\in\PP,\ j\ge1\\p^j\le x}}
      (\log p)\,\E_p D_{k_p^j}Q_{\xi,\eta}\right|
       &\ll \sqrt{x}\big(\Lambda^3\Lx+\Lx^2\big),\label{eq:pw-power}\\
 \left|\sum_{\substack{p\in\PP\\p\le x}}\E_p D_{k_p}Q_{\xi,\eta}\right|
       &\ll \sqrt{x}\big(\Lambda^3+\Lx\big).\label{eq:pw-prime}
\end{align}
\end{proposition}

\subsection{The profile inequalities}
We specify all the input from the proof of \cite[Theorem 16.2]{Chen}
that is used in this section. The argument from these inequalities
to Proposition~\ref{prop:waves} applies to any compact matrix group
with these data. In particular it requires uniformity in neither
the representations in \eqref{eq:matrix} nor the degrees in
Theorem~\ref{th:fixed}.

Fix a sufficiently small $h\in(0,\log 2)$. A band is an interval
$J_0=(a,a+h)$ in the variable $t$. A profile is a bounded
nonnegative Borel function $P(t,s)$ on $\R\times K$ with compact support.
It specifies the region $0\le u<P(t,s)$ in an auxiliary height
coordinate $u$. Put
\[
  m(P)=\int P(t,s)\,\dd t\,\dd s,\qquad
  n(P)=\int e^tP(t,s)\,\dd t\,\dd s .
\]
We use the following costs on one band. Finiteness of the cost
means that a profile is regular. The cost is lower semicontinuous
for the distance given by the measure of the symmetric difference
of the two subgraphs. For $0\le P\le B\one_{J_0}$
the cost at width $w=hB$ is nonnegative and submodular,
\begin{equation}\label{eq:submod}
 C_w(P\vee Q)+C_w(P\wedge Q)\le C_w(P)+C_w(Q).
\end{equation}
Here $\vee,\wedge$ are pointwise maximum and minimum.
For regular profiles the dependence on width is
\begin{equation}\label{eq:affine}
                     C_w(P)=w n(P)+\kappa(P).
\end{equation}
Regularity and $\kappa(P)$ are independent of the enclosing band
and height, also on restriction to subintervals for the resulting
profile. These are \cite[(16.7) and \S\S 16.2--16.4]{Chen},
after the change of coordinates to the actual group $K$. In
particular the measure for heights is $\dd t\,\dd s\,\dd u$ by
\cite[Proposition 16.3]{Chen}.

Use $[v]_0^1=\min(1,\max(0,v))$. For any fixed bounded interval
$D_0$ and affine form $l$ in $j_K(s)$,
\begin{equation}\label{eq:layers}
 \int_{D_0} C_{hB}\big(B\one_{J_0}[l(s)-z]_0^1\big)\,\dd z
                      \ll_{D_0,l,h} e^a B^2 .
\end{equation}
This follows from \cite[(16.3), \S 16.3]{Chen} by multiplying
the normalized cost by $hB$. It holds for \emph{all} $B>0$.
For the full band $C_{hB}(B\one_{J_0})\ll_h e^a B^2$ by taking
$l=0$ and $-2\le z\le-1$. The bound in \eqref{eq:layers} is
uniform on any fixed bounded set of coefficients of $l$. To see
this, enclose the coefficients in a cube and express $l-u/B$
as a convex combination of the vertex tests $l_i-u/B$.
Add the same constant to make the tests nonnegative on the
box and include $D_0$ in the range after the shift. The integral
of the costs of superlevel sets is positively homogeneous and
subadditive by the sorting argument of \cite[\S 16.3]{Chen}.
Indeed for sums of equally weighted indicators one sorts by
successive maxima and minima using \eqref{eq:submod}. For bounded
variables use equally spaced levels with an offset in one mesh
interval. Averaging the offset recovers the exact cost integral,
and lower semicontinuity gives the inequality on passing to the
limit. Bounding the integral by the sum of the finitely many
vertex bounds proves the assertion.

Two further estimates are needed. Put $b_a=e^{-a/2}$. If
$0\le P\le b_a\one_{J_0}$ is regular and the band is partitioned
into $n$ intervals $I$, then
\begin{equation}\label{eq:pieces}
 \sum_I C_{hb_a}(P\one_I)
         \le C_{hb_a}(P)+O_h(\log(2n)).
\end{equation}
This is \cite[(16.11), proof on p.~141]{Chen}. Its proof uses
submodularity with the full profiles on the pieces and applies
to every such $P$. For regular profiles $P_i$ on disjoint short
intervals, set $P=\sum_i P_i$ and $L_p=\log p$. By
\cite[Lemma 16.4]{Chen},
\begin{align}
 \mathcal R(P)&=\sum_{p\in\PP,\ j\ge1} L_p
     \int e^tP(t,s)\,\E_p P(t+jL_p,sk_p^j)\,\dd t\,\dd s ,
             \label{eq:contact}\\
 \mathcal R(P)&\le m(P)n(P)+\sum_i\kappa(P_i).
             \label{eq:gain}
\end{align}
Finally, for $P_*(t,s)=e^{-t/2}\one_{(0,T)}(t)$ there is a
sequence $T\to\infty$, independent of our tests, on which
\begin{equation}\label{eq:scalar}
                  m(P_*)n(P_*)-\mathcal R(P_*)\le C_0 T
                  \qquad(C_0>0).
\end{equation}
For this last scalar estimate see \cite[Lemma 16.6]{Chen}.

\subsection{Sampling a frequency}
The point of the next lemma is that the oscillation in the mean
has an amplitude independent of the frequency.
\begin{lemma}\label{lem:sample}
Let $v$ be the real or imaginary part of $e_\xi$ or its negative.
There is a random regular profile $Q$ on $J_0$, with
$0\le Q\le b_a\one_{J_0}$, such that
\[
 \E Q=b_a\one_{J_0}(1/2+\pi^{-2}v),\qquad
 \E C_{hb_a}(Q)\ll_h(1+|\xi|)^3 .
\]
\end{lemma}

\begin{proof}
Write $b=b_a$. Choose $\lambda\asymp 1+|\xi|$, $\lambda\ge1$,
and a linear form $l$ of bounded coefficients with $|l|\le1$
on $K$ and $\pi\lambda l(s)=\xi\cdot j_K(s)$. Define
\[
        T_0(y)=1-\dist(y,2\Z),\qquad
        Q=b\one_{J_0}[T_0(\lambda l(s)+\theta)-z]_0^1 .
\]
Choose $z$ uniformly in $[-1,1]$ independently of $\theta$.
For $0\le w\le1$ the $z$ average of $[w-z]_0^1$ is $1/4+w/2$.
The mean of $T_0$ on a period is $1/2$ and
$\frac12\int_0^2 T_0(y)\cos(\pi y)\,\dd y=2/\pi^2$.
Densities $(1\pm\cos(\pi\theta))/2$ on $[0,2]$ give the two
cosine signs. Densities $(1\mp\sin(\pi\theta))/2$ give the
corresponding sine signs.

Fix $\theta$. The tent at $2m$ is the minimum of the two affine
functions $1\pm(\lambda l+\theta-2m)$. Their minima, maximized over
$|2m|\le\lambda+4$, give $T_0(\lambda l+\theta)$. Clipping
commutes with both operations. By \eqref{eq:submod} and
nonnegativity we can bound the cost by the sum of the costs
of the individual clipped functions. For each sign the translated
thresholds $w=z-1\mp\theta\pm2m$ run through intervals with
disjoint interiors contained in $[-C\lambda,C\lambda]$.
It therefore suffices to bound, for each choice of sign,
\begin{equation}\label{eq:slope}
  \int_{-C\lambda}^{C\lambda}
       C_{hb}\big(b\one_{J_0}[\pm\lambda l-w]_0^1\big)\,\dd w .
\end{equation}
Set $B=\lambda b$ and $W=hB$. The profile inside this integral is
\[
 \min\big\{ b\one_{J_0},\
             B\one_{J_0}[\pm l-w/\lambda]_0^1\big\}.
\]
By \eqref{eq:affine} we may increase the width from $hb$ to $W$.
At width $W$ the cost of the maximum is nonnegative in the larger
box. Thus the minimum costs at most the sum of the two costs.
The first is $O_h(\lambda)$ by \eqref{eq:affine} and the full
band bound. The second integrates to $O_h(\lambda e^a B^2)$
by \eqref{eq:layers}. Since $e^a b^2=1$, \eqref{eq:slope} is
$O_h(\lambda^3)$. The finite maxima and minima are regular for
almost every choice of thresholds. Measurability follows from
rank continuity of the clipped profiles and lower semicontinuity
of cost. This proves the lemma.
\end{proof}

\subsection{Modulation and inversion}
\begin{proof}[Proof of Proposition~\ref{prop:waves}]
Let $u_\xi=e_\xi-\int_K e_\xi$ and set
$F=u_\xi+\alpha u_\eta$ for $\alpha\in\{1,-1,\ii,-\ii\}$.
Put
\[
   c_F(k)=\int_K\overline{F(s)}F(sk)\,\dd s .
\]
We will prove \eqref{eq:pw-power} with $D_{k_p^j}Q_{\xi,\eta}$
replaced by $c_F(k_p^j)$. Multiplying by $\overline\alpha$ and
averaging the four identities then selects precisely the desired
mixed term, since right translation preserves Haar measure.

The real and imaginary parts of $F$, their negatives and zero
can all be sampled with means $b_a(1/2+c v)$ on a full band,
with the same absolute $c>0$ and expected costs $O_h(\Lambda^3)$.
Indeed, for a signed part $v$ of one wave, mix the sample of
Lemma~\ref{lem:sample} equally with a choice of full or zero
height, taking full height with probability $1/2-\pi^{-2}\int_K v$.
This replaces $v$ by its centered version and halves the amplitude.
An equal mixture for the two summands gives $c=1/(4\pi^2)$.
For zero use the fair choice of full or zero height.

Fix $T\ge1$ and $\tau\in\R$. Use two trials with $A$ respectively
the real and imaginary parts of $e^{-\ii\tau t}F(s)$. In each
trial we realize
\begin{equation}\label{eq:mod}
             \E P=P_*(1/2+c A/4).
\end{equation}
Here and below the auxiliary sampling is independent of the prime
evaluations. Divide $(0,T)$ into bands of length $h$, extending the
last before cutting it at $T$. Work independently on each band.
Draw the five samples just constructed once per band. Write
$A=d_1(t)v_1(s)+d_2(t)v_2(s)$ using the two parts of $F$.
Both $|d_r|\le1$ and $|d'_r|\le|\tau|$.
On each of $O_h(1+|\tau|)$ subintervals $(l,r')$ with
$|\tau|(r'-l)\le1$, choose among the following alternatives,
independently of the five samples.
\begin{itemize}[leftmargin=1.55em]
\item For $j=1,2$ use the sample for
$\operatorname{sgn}(d_j(l))v_j$ on the whole subinterval with
probability $|d_j(l)|/4$.
\item For $j=1,2$, with density $|d'_j(y)|\,\dd y/4$,
use the sample for $\operatorname{sgn}(d'_j(y))v_j$ after $y$
and the sample for zero before $y$.
\end{itemize}
The sum of the probabilities is at most one. For the remaining probability
use the sample of mean $b_a/2$ corresponding to the zero test. This realizes $b_a(1/2+c A/4)$ by the
fundamental theorem of calculus. Retain this profile only where
$z<e^{-(t-a)/2}$ for one independent uniform $z\in[0,1]$ per band,
setting it to zero elsewhere. This proves \eqref{eq:mod}. On a
common subdivision the number of pieces remains $O_h(1+|\tau|)$.
Applying \eqref{eq:pieces} to the five samples and using
$\kappa(Q)\le C_{hb_a}(Q)$ on the selected pieces gives an
expected upper bound
\[
               O_h\big(\Lambda^3+\log(2+|\tau|)\big)
\]
per band for their total contribution to \eqref{eq:gain}.

For fixed $T,\tau,\xi,\eta$, apply \eqref{eq:gain} to the sampled
profiles before taking expectations. Every shift in \eqref{eq:contact} is longer than $h$. Independence
across bands gives $\E\mathcal R(P)=\mathcal R(\E P)$.
For $\E(m(P)n(P))$ the terms involving the same band contribute
an error $O_h(T)$, since on that band the two masses are bounded
by $O_h(e^{-a/2})$ and $O_h(e^{a/2})$. The linear terms vanish
because $F$ has Haar mean zero. For $\ell'=jL_p$ put
\[
        b_{\ell'}=L_p p^{-j/2}\E_p c_F(k_p^j).
\]
Adding \eqref{eq:gain} in the two trials and using
$\Re z\Re w+\Im z\Im w=\Re(\bar z w)$ gives
\[
 \frac{c^2}{16}\Re\sum_{\ell'<T}(T-\ell')e^{-\ii\tau\ell'}b_{\ell'}
 \le \tfrac12\big(m(P_*)n(P_*)-\mathcal R(P_*)\big)
          +O_h\big(T(\Lambda^3+\log(2+|\tau|))\big).
\]
In particular, on the sequence of \eqref{eq:scalar} the finite measure
\[
 M_T=\sum_{\ell'<T}(1-\ell'/T)
       (b_{\ell'}\delta_{\ell'}+\overline{b_{\ell'}}\delta_{-\ell'})
\]
has real Fourier transform bounded above by
$C(\Lambda^3+\log(2+|\tau|))$. We use the convention
$\widehat g(\tau)=\int e^{-\ii\tau t}g(t)\,\dd t$.
Choose a nonnegative Schwartz function $w$ at least one on $[-1,1]$
whose transform is supported in $(-\log2,\log2)$, by squaring the
modulus of the transform of a smooth bump of sufficiently small support.
The integral of $w(\tau-u)\widehat M_T(\tau)$ over $\R$ is zero by
the support gap of $M_T$. Its positive part has integral
$O(\Lambda^3+\log(2+|u|))$, and hence so does the negative part.
It follows that
\begin{equation}\label{eq:localfourier}
        \int_{u-1}^{u+1}|\widehat M_T(\tau)|\,\dd\tau
                       \ll\Lambda^3+\log(2+|u|).
\end{equation}

For clarity, the last step uses the gap between consecutive integers.
Let $n=\lfloor x\rfloor$, $y=\log(n+1/2)$ and $\delta=1/(10n)$.
Multiply $e^{t/2}$ by a fixed smooth rise from zero to one between
$(\log 2)/2$ and $\log2$ and a smooth fall from one to zero on
$[y-\delta,y+\delta]$. The latter interval contains no logarithm of
an integer. The resulting function $g$ has
$\|g\|_1+\|g'\|_1\ll\sqrt x$ and $\|g'''\|_1\ll\sqrt x\delta^{-2}$.
Thus
\[
  |\widehat g(\tau)|\ll
      \frac{\sqrt x}{(1+|\tau|)(1+\delta|\tau|)^2}.
\]
By Fourier inversion and \eqref{eq:localfourier},
\[
 \left|\int g\,\dd M_T\right|
   \ll\sqrt x \sum_{m\ge0}
       \frac{\Lambda^3+\log(2+m)}{(1+m)(1+\delta m)^2}
   \ll\sqrt x(\Lambda^3\Lx+\Lx^2).
\]
Only finitely many atoms meet the support for this $x$.
Let $T\to\infty$ on the chosen sequence. This gives the bound
for $c_F$, hence \eqref{eq:pw-power}. Since $|D_uQ_{\xi,\eta}|\le2$,
the powers with $j\ge2$ cost $O(\sqrt x\Lx)$.
Partial summation proves \eqref{eq:pw-prime}.
\end{proof}
\section{From plane waves to sets}\label{sec:sets}

\subsection{A positive measure on two copies of the image group}
Embed $H$ in $\R^N$ using real and imaginary parts of the matrix
entries and indicators of the finite labels. Set
$M_0=H\times H\subset\R^{2N}$, of dimension $2d$ by
Lemma~\ref{lem:dimension}, with probability measure
$\omega=\dd h_H\otimes\dd h_H$. The two copies are useful because
$s^{-1}t$ recovers $u$ from the pair $(s,su)$.

For each $p\in I\cap\PP$ take Haar $s\in K$ independently of the
evaluation at $p$, and put $t=sk_p$. For representatives $r,l$ of
$K/K_0$, on the event $sr,tr\in lK_0$ put one unit mass at
\[
             \big(\rho(l^{-1}sr),\,\rho(l^{-1}tr)\big).
\]
Sum the expectations over $p,r,l$ to define a positive measure
$\nu_I$ on $M_0$. Define
$\mathcal Z(u,v)=Z(u^{-1}v)$. The event holds for exactly one $l$
when $k_prK_0=rK_0$, and for none otherwise. On this event the
quotient of the two coordinates is $\rho(r^{-1}k_pr)$.
Consequently Lemma~\ref{lem:return} with $a=1$ gives, for bounded
Borel $f$,
\begin{align}
 \sum_{q_v\in I}f(z_v)
       &=\int_{M_0} f\circ\mathcal Z\,\dd\nu_I
                +O(\sqrt{x}\|f\|_\infty),\label{eq:pairmeas}\\
 \int_{M_0} f\circ\mathcal Z\,\dd\omega&=\mu(f).
                   \label{eq:pairmean}
\end{align}
The first error accounts for the excluded places and the places
of residue degree at least two, which lie over $p\le\sqrt{2x}$.
The second equality is \eqref{eq:push} and Haar invariance.

\begin{lemma}\label{lem:ambient}
For $\zeta\in\R^{2N}$,
\begin{equation}\label{eq:ambient}
  \left|\int e^{\ii\zeta\cdot z}\,\dd(\nu_I-L(I)\omega)(z)\right|
     \ll\sqrt x\big((1+|\zeta|)^3+\Lx\big) .
\end{equation}
In particular, for $G\in C_c^\infty(\R^{2N})$, with
$\mathcal B_j(G)=\int(1+|\zeta|)^j|\widehat G(\zeta)|\,\dd\zeta$,
\begin{equation}\label{eq:fouriertransfer}
 \left|\int G\,\dd(\nu_I-L(I)\omega)\right|
   \ll\sqrt x\big(\mathcal B_3(G)+\Lx\mathcal B_0(G)\big).
\end{equation}
\end{lemma}
\begin{proof}
For fixed $r,l$ the two exponential factors pull back to plane
waves on the original matrix coordinates of $s,t$ on their
respective cosets. Each linear map is fixed. The finite labels
extend as linear forms on label indicators. The indicator $b(s)$
of $sr\in lK_0$ does too, so
$ b(s)=(1-\exp(\ii\pi b(s)))/2$.
Thus the product including both indicators is a sum of at most
four constant multiples of $Q_{\xi,\eta}$ with
$1+|\xi|+|\eta|\ll 1+|\zeta|$.
Apply \eqref{eq:pw-prime} at the endpoints. For independent Haar
$s,t$ the two coset conditions have joint probability
$[K:K_0]^{-2}$, and the conditional law after projection is
$\omega$. The sum over $r,l$ cancels this probability.
For the scalar count we use
$\#(I\cap\PP)=L(I)+O(\sqrt{x}\Lx)$, the classical consequence
of the Riemann hypothesis for $\zeta_\Q$ \cite{Schoenfeld},
using \cite[Theorem 1.1]{ERH} with field $\Q$.
This proves \eqref{eq:ambient}. Fourier inversion gives
\eqref{eq:fouriertransfer}.
\end{proof}

\subsection{Extension at a single scale}
Write $n=2N$, $m=2d$. The compact smooth submanifold $M_0$ of
$\R^n$ has an $r$ neighborhood of volume $O(r^{n-m})$.
Indeed $O(r^{-m})$ balls of radius $r$ suffice by a finite smooth
atlas. Fix a nonnegative smooth mollifier $\eta$ supported in the
unit ball, of integral one, and put $\eta_r(z)=r^{-n}\eta(z/r)$.
Let $\chi_r$ be the convolution of $\eta_{r/8}$ with the indicator
of the $r/4$ neighborhood of $M_0$. It is one on $M_0$,
is supported within $r/2$ of $M_0$, and has derivatives of order $j$
bounded by $O_j(r^{-j})$.

We will use the following elementary estimate. Suppose $0<r\le1$,
$G$ has support of volume at most $V$ and
$\|\partial^\alpha G\|_\infty\le C_\alpha A r^{-|\alpha|}$
through an integer order $s>n/2+3$. Then
\begin{equation}\label{eq:tube}
           \mathcal B_j(G)\ll A V^{1/2}r^{-n/2-j}
                         \qquad(j=0,3).
\end{equation}
By Plancherel the $L^2$ norm of $(1+r|\zeta|)^s\widehat G$
is $O(AV^{1/2})$. Cauchy--Schwarz against
$(1+|\zeta|)^j(1+r|\zeta|)^{-s}$ proves \eqref{eq:tube}.
The constants depend only on $s,n$ and the displayed derivative
constants.

\begin{proof}[Proof of Theorem~\ref{th:sets}(i) and (ii)]
The map $\mathcal Z$ is polynomial in the matrix coordinates on
each pair of labels, since $u^{-1}=u^*$ in unitary coordinates.
For part (i), extend $f\circ\mathcal Z$ smoothly from $M_0$ with
compact support. Such an extension follows by using the given
neighborhoods, separating the labels and inserting smooth cutoffs.
Equations \eqref{eq:pairmeas}--\eqref{eq:fouriertransfer} prove (i).

For (ii), take a bounded compactly supported H\"older extension
$F$ of $f\circ\mathcal Z$ with norm $O(1)$. For each real component
one may use the infimum extension for the metric $|z-z'|^\gamma$,
followed by a fixed cutoff. Let $F_r=\eta_r*F$. On $M_0$ the
approximation error is $O(r^\gamma)$.
For dyadic $r$ form
\[
                   G_r=\chi_r(F_r-F_{2r}).
\]
The difference is taken before localization. The zeroth derivative
of the difference is $O(r^\gamma)$, and for positive orders use
the zero integral of each derivative of the mollifier. Hence
$\|\partial^\alpha G_r\|_\infty\ll_\alpha r^{\gamma-|\alpha|}$.
By \eqref{eq:tube},
\[
              \mathcal B_j(G_r)\ll r^{\gamma-d-j}.
\]
Sum from a fixed initial scale down to a dyadic scale $\delta$,
adding a fixed cutoff times the initial approximation.
The sum restricts to $F_\delta$ on $M_0$ and has
$\mathcal B_3\ll\delta^{\gamma-d-3}$.
By \eqref{eq:ambient} at zero, $\nu_I(M_0)\ll L(I)$ when $R\le1$.
As $L(I)\asymp Y/\Lx$ for $x\ge3$, \eqref{eq:fouriertransfer}
and \eqref{eq:pairmeas} give a normalized error
\[
               \ll \delta^\gamma+R\delta^{\gamma-d-3}.
\]
Take $\delta\asymp R^{1/(d+3)}$ to obtain (ii).
\end{proof}

\subsection{Boundaries in the group}
We need uniform control even when a coefficient is constant on
an entire connected component.
\begin{lemma}\label{lem:boundary}
Put $E=\mathcal Z^{-1}(B)\subset M_0$ for $B$ of complexity at
most $M$. The relative boundary $\partial_{M_0}E$ can be covered by
$O_M(r^{1-m})$ balls of radius $r$, $0<r\le1$, if $m\ge1$.
Its $r$ neighborhood in $M_0$ has $\omega$ measure $O_M(r)$.
When $m=0$ the relative boundary is empty.
\end{lemma}
\begin{proof}
The compact matrix group $H$ is real algebraic in the indicated
coordinates. Indeed each point outside $H$ has a right $H$ orbit
disjoint from $H$ in the ambient matrix space, with the label
written in its permutation representation. Separate the two
compact sets by a real polynomial using uniform approximation.
Averaging this polynomial under right multiplication by $H$ and
subtracting its value at the identity gives a polynomial zero on
$H$ and nonzero at the point. The ideal of all such vanishing
polynomials is finitely generated. Label indicators and regular
permutation matrices are related by linear maps on their spans.
This also proves the assertion for $M_0$.

Work on each of the finitely many connected components, which
are fixed semialgebraic manifolds. After pullback, the defining
sign tests have bounded degrees and number. Substitute the actual
truth value of every test whose polynomial is identically zero
on that component. Away from the zeros of the remaining polynomials
all signs are locally constant. Each remaining zero set has dimension
at most $m-1$ by real analyticity on a connected component.
For bounded semialgebraic sets of this dimension and fixed format,
the covering estimate of Zhang and Kileel
\cite[Theorem 2.6 and Lemma 2.18]{ZK} gives the asserted bound,
uniformly in the coefficients. For dimension zero one can also use
their Lemma 2.3. A ball of radius $2r$ has measure $O(r^m)$ on the
fixed group, proving the measure bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sets}(iii)]
For $E\subset M_0$ as in the lemma take the ambient smooth functions
\[
   U_r=\eta_r*\one_{\{\dist(\,\cdot\,,E)<2r\}},\qquad
   V_r=1-\eta_r*\one_{\{\dist(\,\cdot\,,M_0\setminus E)<2r\}}.
\]
Use distance $+\infty$ to the empty set. On $M_0$ they satisfy
$0\le V_r\le\one_E\le U_r\le1$ for every convention on the
boundary. For all sufficiently small $r$, uniformly in $E$, the difference
on $M_0$ is supported within $O(r)$ of the relative boundary. In fact two points in the compact manifold
at sufficiently small Euclidean distance can be joined inside it
by a path of length at most a constant times that distance, by a
finite collection of graph charts. Points in different components
are separated. Thus $\int(U_r-V_r)\,\dd\omega\ll_M r$.

For $W=U$ or $V$, use $G_r=\chi_r(W_r-W_{2r})$.
Its derivatives of order $j$ are $O_j(r^{-j})$.
For sufficiently small $r$ its ambient support is within $O(r)$ of $\partial_{M_0}E$.
Indeed, within $r/2$ of $M_0$ both scales of an upper approximation
are one if a nearest point belongs to $E$. If the nearest point
is outside $E$ and one of the upper approximations is positive,
there is a point of $E$ within $O(r)$, so the path argument applies.
For the lower approximations use the complement.
Lemma~\ref{lem:boundary} gives support volume $O_M(r^{n-m+1})$.
The finitely many coarse scales are harmless. For $m=0$ the
differences eventually vanish. Hence \eqref{eq:tube} gives
\[
                \mathcal B_j(G_r)\ll_M r^{1/2-d-j}.
\]
Telescoping as above, the two extensions at scale $\delta$ have
$\mathcal B_3\ll_M\delta^{-d-5/2}$. Positivity of $\nu_I$ allows
us to sandwich its mass on $E$. Equations \eqref{eq:pairmeas}
and \eqref{eq:fouriertransfer} now bound the normalized error by
\[
                 O_M\big(\delta+R\delta^{-d-5/2}\big).
\]
Choosing $\delta\asymp R^{1/(d+7/2)}$ proves \eqref{eq:sets}.
All approximations here take place on the group before taking
the spectrum. In particular a component mapped to an endpoint
is counted with its prescribed weight.
\end{proof}
\section{Applications}\label{sec:applications}

\subsection{Tensors and convergence in the order of the primes}
Use geometric Frobenius on cohomology. For integers $n_i\ge1$
and $0\le r_i\le 2n_i g_i$ put
\[
   W=\left(\bigotimes_i H^{r_i}_{\rm et}
           (A_{i,\bar k}^{\,n_i},\overline{\Q}_\ell)\right)\otimes\tau,
   \qquad w=\sum_i r_i ,
\]
where $\tau$ is a continuous representation of finite image
factoring through $\Delta$. Enlarge $F$ and $S$ if necessary. Put
$T_v=q_v^{-w/2}\Frob_v|_W$ and
\[
   e(W)=\begin{cases}
    \dim W(w/2)^{\Gal(\bar k/k)} & \text{if $w$ is even},\\
    0 &\text{if $w$ is odd}.
   \end{cases}
\]

\begin{corollary}\label{cor:Euler}
The two estimates \eqref{eq:powers} and \eqref{eq:primes} hold with
summands $\Tr(T_v^j)-e(W)$ and $\Tr(T_v)-e(W)$, respectively,
retaining the displayed weight in \eqref{eq:powers}. On
$\Re s>1/2$ the logarithm of
\begin{equation}\label{eq:Euler}
       \frac{L^S(W,s+w/2)}{\zeta_k^S(s)^{e(W)}}
       =\prod_{v\notin S}
            \frac{(1-q_v^{-s})^{e(W)}}
                 {\det(1-q_v^{-s}T_v)}
\end{equation}
converges locally uniformly when the factors are taken in order
of norm, using the local logarithms vanishing at $q_v^{-s}=0$.
For $s$ in a compact subset $\Omega$ of that half plane, the
tail of the logarithm from $q_v>x$ is
$O_{\Omega,W}(x^{1/2-\Re s}\Lx)$.
\end{corollary}

\begin{proof}
The trace of $T_v^j$ is $f(z_v^{(j)})$ for a polynomial test.
Indeed, each exterior power trace is a signed coefficient of the
$n_i$th power of the corresponding polynomial, and the twist
contributes the character of $\tau$ on the inverse of the label.
By \eqref{eq:primes} and partial summation the series
\[
        \sum_{v\notin S}(\Tr T_v-\mu(f))q_v^{-s}
\]
has the asserted tail bound for $\Re s>1/2$. In the logarithm,
the terms with $j\ge2$ converge absolutely there and the same tail
costs $O_{\Omega,W}(x^{1-2\Re s})$. Thus on the real axis as
$s\downarrow1$ the logarithm of $L^S(W,s+w/2)$ equals
$\mu(f)\log\zeta_k^S(s)+O(1)$.

Apply \cite[Theorem 9.2 and Corollary 9.5]{VII} to the dual
of the untwisted tensor with arithmetic Frobenius, and use the
Artin twist with the convention of \cite[Definition 9.1]{VII}.
The untwisted local polynomials are integral, all conjugate roots
have absolute value $q_v^{w/2}$, and the representation is
semisimple by the result for tensor constructions on $H^1$ there.
Dualizing preserves the multiplicity of the trivial representation.
The pole order at $s=1$ is therefore $e(W)$, giving
$\mu(f)=e(W)$ by comparison of the coefficients of
$\log\zeta_k^S(s)$. This proves the estimates and identifies the
exponential of the convergent series with \eqref{eq:Euler} by
agreement on $\Re s>1$.
\end{proof}

For the single cohomological degree of a power, one may start
directly with the estimate centered at $\dim W^{K'}$ in the
notation of \cite[p.~158]{Chen}. Here $K'$ is our $K_0$,
and the measured representation is the one in \cite[(20.2)]{Chen}. The same
pole comparison identifies that integer. The extra conclusion
in \eqref{eq:Euler} concerns convergence of the ordered product
at every point of the open half plane. Compare the continuation
and cutoff statements of \cite[Proposition 3.1]{VII}.

\subsection{Small targets}
In the next estimate the complexity of a target can be arbitrary.
For a subset $B$ of the observation space let $B_r$ be its open
$r$ neighborhood with respect to the metric of \S\ref{sec:results}.

\begin{corollary}\label{cor:thin}
Let $B$ be Borel and suppose that $\mu(B_r)\le C r^\beta$ for
$0<r\le1$ with $0<\beta\le d$. Uniformly in such sets, for $R\le1$,
\[
            N_I(B)\ll_{C,\beta} L(I)R^{\beta/(d+3+\beta/2)} .
\]
\end{corollary}
\begin{proof}
The map $\mathcal Z$ is Lipschitz on $M_0$. Hence the neighborhood
of radius $r$ of $E=\mathcal Z^{-1}(B)$ in $M_0$ has measure
$O(r^\beta)$. A maximal $r$ separated subset of $E$ has
$O(r^{\beta-m})$ elements by the lower volume bound for disjoint
balls of radius $r/3$ on $M_0$. Its $r$ balls cover $E$.
For the majorant $U_r$ above, the support of $\chi_r U_r$ thus
has ambient volume $O(r^{n-m+\beta})$. The integral against
$\omega$ is $O(r^\beta)$. Equations \eqref{eq:tube}
and \eqref{eq:fouriertransfer} applied just at scale $r$ give
\[
      N_I(B)/L(I)\ll r^\beta+Rr^{-d-3+\beta/2}.
\]
Set $r=R^{1/(d+3+\beta/2)}$.
\end{proof}

\begin{example}[Several prescribed coefficients]\label{ex:several}
Suppose the matrix projection of $J$ is the product
$\prod_i\USp(2g_i)$. Select $a$ distinct entries from the lists of
the first $g_i$ nonconstant coefficients of the respective
polynomials, $1\le a\le\sum_i g_i$. The number of primes in $I$
where these entries take any prescribed values is
\[
                 \ll L(I)R^{a/(d+3+a/2)} .
\]
The bound is uniform in the values and still holds on imposing
a finite label. Indeed, on one factor put $t_j=2\cos\theta_j$.
The Weyl density \cite[Proposition 3.2]{Lachaud} is proportional to
\[
           \prod_{j<l}(t_j-t_l)^2\prod_j(4-t_j^2)^{1/2}.
\]
Passing to elementary symmetric functions removes one absolute
Vandermonde factor. Off the diagonals this change has bounded
multiplicity, and the diagonals have measure zero. The first $g_i$
coefficients of $\prod_j(1-t_j T+T^2)$ are a triangular change
of these symmetric functions with diagonal entries $\pm1$.
Thus their joint density is bounded with compact support, and
so are the indicated marginals of the product law. Apply
Corollary~\ref{cor:thin} with $\beta=a$.
\end{example}

\begin{example}[An atom at the endpoint]
For $y^2=x^3-x$ over $\Q$ the trace at an odd prime vanishes
exactly when $p\equiv3\bmod4$. In that class the substitution
$x\mapsto-x$ cancels the quadratic character sum. For
$p\equiv1\bmod4$ the full rational $2$-torsion forces the point
count to be divisible by four, whereas $p+1\equiv2\bmod4$.
Apply Theorem~\ref{th:sets}(iii) to the singleton $\{0\}$ and
use the prime number theorem in arithmetic progressions. The
normalized trace law therefore has an atom of mass $1/2$ at zero.
The estimate treats either choice of endpoint in an adjacent interval.
\end{example}

\end{document}